\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,microtype}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Wait-free FIFO queues from registers and test-and-set},pdfauthor={Toru Tanaka}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{example}[theorem]{Example}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\common}{\ensuremath{\mathrm{Common}_2}}
\newcommand{\N}{\mathbb N}
\newcommand{\emptyq}{\mathsf{EMPTY}}
\newcommand{\ack}{\mathsf{ACK}}
\newcommand{\tas}{\mathsf{TAS}}
\newcommand{\appendop}{\mathsf{append}}
\newcommand{\putop}{\mathsf{put}}
\newcommand{\cert}{\mathsf{certify}}
\newcommand{\enroll}{\mathsf{enroll}}
\newcommand{\post}{\mathsf{post}}
\newcommand{\offer}{\mathsf{offer}}
\newcommand{\test}{\mathsf{test}}
\newcommand{\peek}{\mathsf{read}}
\newcommand{\ranks}[1]{[0,#1)}
\newcommand{\first}{\operatorname{free}}
\newcommand{\V}{\mathcal V}
\newcommand{\News}{\mathsf{News}}
\newcommand{\Level}{\mathsf{Level}}
\newcommand{\Mark}{\mathsf{Mark}}
\newcommand{\Bit}{\mathsf{Bit}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\code}[1]{\texttt{#1}}

\title{Wait-free FIFO queues from registers and test-and-set}
\author{Toru Tanaka\thanks{Human sponsor, project administrator, and submitter. No human authorship of the mathematical proof, Lean~4 formalization, or exposition is claimed, and none of the technical content has been verified or understood by a human at submission time. AI systems (OpenAI Codex, Google Gemini, and Anthropic Claude) were used across proof discovery, Lean~4 formalization, manuscript drafting, and pre-submission cross-vendor auditing (per-commit model identifiers were not logged in the upstream repository). Theorem~\ref{th:main} is machine-checked in Lean~4 (\texttt{v4.35.0}) using only standard axioms (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}) in the standalone repository \href{https://github.com/truth-mines/common-two-queue/commit/e46e3efc6a638816f86436931ac4fc3b23443c47}{\texttt{truth-mines/common-two-queue}} (pinned commit \texttt{e46e3efc6a638816f86436931ac4fc3b23443c47}) and the upstream repository \href{https://github.com/tomato414941/truth-mines/commit/ecdf5b842fadd8c0838d3d60b77165b2375c49c7}{\texttt{tomato414941/truth-mines}} (pinned commit \texttt{ecdf5b842fadd8c0838d3d60b77165b2375c49c7}); see Section~\ref{sec:lean}.}\\
\small ORCID: \href{https://orcid.org/0009-0000-1892-9641}{\nolinkurl{0009-0000-1892-9641}}}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
We give a deterministic wait-free linearizable implementation of an
initially empty, unbounded FIFO queue from atomic read/write registers
and test-and-set bits. Any of the finitely many processes may repeatedly
enqueue and dequeue. The construction settles the queue question for
\common. Its intermediate object lets a caller append a record and
learn the unordered set of earlier records. A dequeue publishes an
interval of possible removal numbers. Inserting that interval into a
replay of the published intervals can displace earlier allocations.
The caller receives the unique newly occupied number, even when it lies
outside the caller's interval. A counting argument bounds retries and
certifies exact empty responses. To recover values, removers use
overlapping sets of candidates and publish them before competing for
items. An injection that is hidden from the processes guarantees enough
candidates after every failure. We prove correctness down to individual
register accesses and test-and-set operations in Lean~4.
\end{abstract}


\section{The queue question}

In a queue, the next successful removal must take the oldest remaining
item. This requirement makes a delay in publishing an item difficult
to handle. A remover cannot wait for the missing writer. If another
remover skips the gap and takes a newer item, it may constrain the
order in which the old writer and the other removers can take effect.
Even deciding that the queue was empty at some point in a call can be
difficult under continuous interference.

Afek, Weisberger and Weisman~\cite{AWW} studied the class \common{}
of objects implementable with the power of two-process consensus.
Test-and-set belongs to this class~\cite{AWW,AGM}.
The queue question asks whether registers and test-and-set suffice for
arbitrarily many processes, with wait-freedom and ordinary
linearizability~\cite[p.~31:2]{ACH}. David~\cite[Conjecture~1.2]{David}
records a conjecture of Li that such an implementation does not exist
for any $n>2$ when every process may perform both operations.
Casta\~neda, Rajsbaum and Raynal~\cite[Sections~6--7]{CRR} discuss the
problem in connection with weaker empty responses. It is also
problem TCS-3416 in the TCS500 collection~\cite{TCS}. We give a
positive answer, refuting the conjecture as stated by David.

\begin{theorem}\label{th:main}
For every fixed integer $n\ge 2$ there is a deterministic wait-free
linearizable implementation of an initially empty, unbounded FIFO
queue from atomic read/write registers and initially clear test-and-set
bits. Each of the $n$ processes can perform both operations arbitrarily
often, with arbitrary finite binary strings as values.
\end{theorem}

\paragraph{Model.}
The processes have distinct names and are sequential. A process invokes
its next operation only after its preceding operation has returned.
A scheduler may interleave individual steps arbitrarily and may stop
any process forever. A register holds one finite binary string and
starts with the empty string. A test-and-set step on a bit returns its
old value and sets it to one. The two banks have independent natural
number addresses. We use unbounded space over time, with finite data
and finite private computation at each step. No process can inspect
another's private state.

An enqueue appends a new occurrence and returns $\ack$. A dequeue
removes and returns the front value, or returns $\emptyq$ without
changing an empty queue. Both responses $\ack,\emptyq$ are tagged
separately from all item responses, including the empty string.
Linearizability~\cite{HW} requires that every finite history admit a
completion and a legal sequential order preserving process order and
all return-before-invocation constraints. Completion may supply responses
to pending calls and discard the others. Our proof can supply responses
to all of them. Wait-freedom means that any caller that keeps taking
steps returns in finitely many of its own steps, independently of other
processes' progress. We claim no resource bound uniform in the length
of the execution.

\paragraph{Prior results.}
David~\cite{David} allows one enqueuer and arbitrarily many dequeuers.
Eisenstat~\cite{Eisenstat} allows two enqueuers and arbitrarily many
dequeuers, and describes Li's complementary restriction to two
dequeuers. Johnen, Khattabi and Milani~\cite[Sections~1.2 and~3]{JKM}
discuss the open case with at least three of each and use
compare-and-swap in their construction.
Attiya, Casta\~neda and Hendler~\cite[Theorem~3]{ACH} prove a
necessary helping condition even for two processes. We will see how
an operation can affect which item another must return.
Attiya, Casta\~neda and Enea~\cite[Theorem~1 of the extended version]{ACE}
rule out even lock-free \emph{strongly} linearizable queues from
interfering primitives for $n\ge4$. Our choice of order for overlapping
enqueues can depend on later removals.
Dhulipala, Kripner and {\v Z}u{\v z}i{\'c}~\cite{DKZ} also show that the
FIFO queue is in \common{} from registers and test-and-set bits, with
optimal $O(n)$ step complexity, an extension to unbounded concurrency,
and a Lean~4 formalization. Their construction uses nested prefixes of a
counter vector and ticket matching, whereas ours routes through an
unordered append log and interval-bid displacement. We make no claim of
priority.

\paragraph{Approach.}
We reduce the problem to two separate questions. First, when should the
queue length change? We compute two nondecreasing counters $L$ and $G$
from an unordered set of records. Their difference will be the queue
length. A delayed remover can claim a number that $G$ passed earlier
in its call. A potential argument certifies an instant with $G=L$
when several consecutive claims fail. Second, which occurrence belongs
to each removal number? A jump of $L$ activates a batch of concurrent
enqueues. A remover can learn enough about its batch to find a distinct
occurrence even if it cannot identify either the whole batch or its
position in the original order of writes. Only the proof chooses a
common order within each batch.

\section{An unordered set of records}\label{sec:records}

We first describe the client of a single intermediate object.
The operation $\appendop(m)$ supplies a fresh name with the message
$m$, adds this record and returns the \emph{set} of all earlier
records. It excludes the record just added. The set carries no ordering
information beyond what the messages and names themselves reveal.
In particular, one can count earlier records of a given kind without
learning which of them came first. Every append, even a read request,
adds a separately named record.

A process names its queue calls by its identifier and a private
invocation counter. Within a call it numbers successive appends locally.
These triples give the fresh record names. Each enqueue of a word $v$
also has a distinct occurrence $x$ encoding its call name and $v$.
Fix an injective natural number encoding, used for deterministic choices.
Write $\mathrm{value}(x)$ for the word encoded by $x$.

Section~\ref{sec:hardware} implements the intermediate object by
registers and test-and-set. It suffices for now to work in a finite
execution of \emph{completed} queue calls and to serialize all their
appends in a single order preserving physical non-overlap. This order
preserves the program order of each call. Every append sees exactly
its predecessors as a set. Section~\ref{sec:progress} justifies
this reduction in the presence of arbitrary pauses and crashes.

\subsection{Certificates and two replays}

A \emph{cut} is a position between consecutive appends, including
the ends of the serialization. All intervals below are intervals of
integers in $\N=\{0,1,\ldots\}$. Let $F$ be the set of preceding records
at a cut. Define $B(F)$ to be the set of occurrences in $\putop$
records and $c(F)$ the number of $\enroll$ records in $F$. Number
enrollments from zero, so an enrollment whose return set is $F$ has
index $c(F)$. The process learns this index from the reply.
The enrollment record itself omits the index.
A \emph{certificate} $(i,U)$ becomes public through either of two messages,
$\cert(i,U)$ and $\post(i,g,U)$. Both say that by enrollment $i$
at least the occurrences in $U$ are available. The latter also
publishes a \emph{bid} for the integer interval $[g,|U|)$ at index $i$.
There will be at most one bid per index. A post can arrive long after
later enrollments have posted.

From the unordered set $F$ compute
\[
 q_F(j)=\max\bigl(\{0\}\cup\{|U|:(i,U)\text{ is public in }F,\ i\le j\}\bigr).
\]
Write $c=c(F)$ and suppress $F$ on the right where clear.
The first replay scans \emph{all} enrollment indices below $c$,
including those with missing bids. Set
\begin{equation}\label{eq:score}
 h_0=0,\qquad h_{j+1}=h_j+\ind_{\{h_j<q_F(j)\}},
 \qquad G(F)=h_c,\qquad L(F)=q_F(c).
\end{equation}
We call $G$ the score and $L$ the limit. In the proof $G$ counts
successful removals already placed in the queue order, including ones
whose owners may still be unknown, and $L$ counts enqueues placed there.

The second replay scans only \emph{posted} bids in increasing order of
enrollment index. Start with no occupied numbers. For each bid $[g,a)$,
occupy the least vacant number in that interval if there is one.
Skip an unsuccessful bid. Denote the final occupied set by $S(F)$.
Write $W(F)$ for the number of indices $j<c$ with no bid in $F$.
All these functions are finite computations on $F$. To find
\[
 \first(S,g)=\min\{r\ge g:r\notin S\}
\]
it suffices to inspect $g,\ldots,g+|S|$.

\subsection{The client}

An enqueue of occurrence $x$ takes two steps in the intermediate object.
\begin{enumerate}
\item Obtain $F$ from $\appendop(\putop(x))$.
\item Append $\cert(c(F),B(F)\cup\{x\})$, ignore its reply and return $\ack$.
\end{enumerate}
A dequeue uses the following procedure. A fresh enrollment is made on
\emph{every} attempt.
\begin{enumerate}
\item\label{it:enroll} Obtain $F$ from $\appendop(\enroll)$.
On the first attempt set the total number of allowed attempts to
$1+W(F)$. Compute $i=c(F)$, $g=G(F)$ and $U=B(F)$.
\item Obtain $H$ from $\appendop(\post(i,g,U))$.
Let $H^+$ be $H$ with this new record added.
\item If $S(H^+)=S(H)$, the attempt failed. In this case repeat from
step~\ref{it:enroll} if any attempts remain, and return $\emptyq$ if
this was the last attempt.
\item In the case $S(H^+)\ne S(H)$, the call receives the number
$r=\first(S(H),g)$. Use the selection procedure of
Section~\ref{sec:selection} on $r$ and the family
\[
 \V=\{\varnothing\}\cup
 \{V:(j,V)\text{ is public in }H^+\}.
\]
Return the value it selects.
\end{enumerate}
Here success is tested by the change in the occupied \emph{set}.
A comparison of individual bid assignments would have the wrong
meaning. A late post can change where another bid parks in the replay
without revoking the number already given to that other call.

\section{Issuing removal numbers}\label{sec:issuing}

We use two orders throughout. In the actual serialization, records
arrive one at a time. At each cut, the two replays use the enrollment
indices recorded or counted by the processes. A single arrival can
change many steps of a replay.

\begin{lemma}[Certificate accuracy]\label{lem:accuracy}
Every certified set $U$ is a prefix of the list of $\putop$ occurrences
in serialization order, regarded as a set. Every public index is at
most $c(F)$. For an enrollment $j<c(F)$ let $a_j$ be the number of
$\putop$ records before it. At this cut,
\[
 q_F(j)\le a_j,\qquad
 \text{and if bid }[g_j,b_j)\text{ is posted at }j,\quad
 b_j=a_j=q_F(j),\quad g_j\le h_j.
\]
At every cut $0\le G\le L\le |B(F)|$. Both $G$ and $L$ are
nondecreasing as records arrive.
\end{lemma}

\begin{proof}
A certificate from an enqueue describes the prefix through its
$\putop$. Its index counts the enrollments before that put.
A certificate from a post describes the prefix just before the
corresponding enrollment and carries that enrollment's index.
These observations give the prefix and index assertions. Every
certificate applicable to $j$ describes occurrences already present
before $j$. Its own post describes \emph{all} of them. The enrollments
have distinct indices, and each generates exactly one post in a
completed execution.

The function $q_F$ is nondecreasing both in its argument and with
the growth of $F$. Equation~\eqref{eq:score} gives $h_j\le q_F(j)$
by induction. Each update $h\mapsto h+\ind_{\{h<q\}}$ is
nondecreasing in both $h$ and $q$, so every already defined $h_j$
can only increase with time. At enrollment $j$, the bidder saw the
then current value of $h_j$ as its score. This proves the inequality
for $g_j$. Adding enrollments only lengthens the replay, proving
monotonicity of $G$. The remaining claims follow from the definition
of $L$ and the prefix property.
\end{proof}

\begin{lemma}[Insertion]\label{lem:insert}
Insert a bid $[g,a)$ anywhere in a fixed replay, preserving the order
of the other bids. If its old final set was $S$, the new final set
is either $S$ or $S\cup\{\first(S,g)\}$.
\end{lemma}

\begin{proof}
Compare the old and new replays after the insertion point and after
each subsequent bid. Immediately after the insertion the assertion
holds. Once the sets agree, they continue to agree. Otherwise write
$T$ for the current old set and $T\cup\{x\}$ for the new one, with
$x=\first(T,g)$. For the next bid $[u,b)$ let $y=\first(T,u)$.

If $y\ne x$ the two replays see the same first vacancy $y$ for
this bid and make the same change. The additional number $x$ is
still the first vacancy from $g$ in the old replay. If $y=x$ and
$x\ge b$, both skip the bid. It remains to consider $y=x<b$.
Then the old replay fills $x$. Either the new replay skips the bid,
making the sets equal, or it fills the first vacancy after $x$.
This is also the first vacancy from $g$ in $T\cup\{x\}$, since both
searches originally reached $x$. The assertion follows by induction.
\end{proof}

Consequently $S$ can only grow as records arrive. Each growth gives
exactly its new number to the poster, and no number can be issued twice.

\begin{example}[A number outside the bid]\label{ex:displace}
A put of $x$ is followed by enrollment $0$. Delay the enqueue's
certificate and the enrollment's post. A put of $y$ and then enrollment $1$ occur,
still without any public certificate. Both enrollments see score
zero. Enrollment $1$ posts $[0,2)$ first, taking number $0$. Its
certificate applies only from index $1$, so $L=2$ and $G=1$.
When enrollment $0$ posts $[0,1)$, the replay fills $0$ and then $1$.
The new poster gets $1$, even though it saw only $x$ at enrollment.
Its certificate raises the credit at index $0$ to one and the score
to two. The previous grant of $0$ stands.
\end{example}

\begin{lemma}[Counting the missing bids]\label{lem:count}
At every cut,
\[
 S\subseteq\ranks{G},\qquad |S|\le G\le |S|+W.
\]
In particular, if $W=0$ then $S=\ranks{G}$.
\end{lemma}

\begin{proof}
At a fixed cut compare the two replays after the first $j$ indices.
Inductively assume that the occupied numbers are all below $h_j$
and that the sum of their count and the number of missing bids
so far is at least $h_j$. This holds initially. At a missing bid,
$h_j$ increases by at most one, so both assertions persist.

For a posted bid its lower endpoint is at most $h_j$ and its upper
endpoint is exactly $q_F(j)$, by Lemma~\ref{lem:accuracy}.
Since $h_j$ is vacant, the first vacancy from the lower endpoint
is at most $h_j$. If the score increases, this vacancy is in the
interval and gets filled. If the score stays the same, any number
filled is strictly below $q_F(j)\le h_j$. This proves both
induction assertions. The cardinality bound and the equality for
$W=0$ follow.
\end{proof}

\begin{proposition}[Successful calls]\label{prop:grant}
For a successful post with number $r$, let $F$ be the cut just before
its enrollment and $H^+$ the cut just after the post. Then
\[
 G(F)\le r<G(H^+).
\]
In a completed execution there is exactly one successful call for each
number below the final score, and there are no other successful calls.
\end{proposition}

\begin{proof}
The first inequality follows from the search starting at $g=G(F)$.
Lemma~\ref{lem:insert} puts $r$ in $S(H^+)$ and Lemma~\ref{lem:count}
gives the strict inequality. The set $S$ starts empty and changes only
by grants. At the end $W=0$. Each successful post terminates the
attempt loop, so the grants also distinguish the successful calls.
\end{proof}

\subsection{The exact empty response}

Call an enrollment \emph{saturated} if $G=L$ just before it.
An empty witness is allowed to be at another caller's enrollment.

\begin{proposition}[Bounded retries]\label{prop:empty}
If a dequeue exhausts its attempts, there is a saturated enrollment
between its first enrollment and its last post, counting the first
enrollment itself.
\end{proposition}

\begin{proof}
At every cut define
\[
 D=|S|+W-G.
\]
Lemma~\ref{lem:count} gives $0\le D\le W$. Consider any interval of
records with no saturated enrollment.
\begin{itemize}
\item Every enrollment increases $W$ by one. It leaves $S$ unchanged
and increases $G$ by one, since the next update in
\eqref{eq:score} compares $G$ with $q_F(c)=L>G$.
\item A post decreases $W$ by one, increases $|S|$ by at most one
and cannot decrease $G$. On failure $|S|$ is unchanged.
\item Other records leave $S,W$ unchanged and cannot decrease $G$.
\end{itemize}
Thus $D$ never increases in this interval, and every failed post
decreases it by at least one. Start just before the first enrollment,
with return set $F$. The caller alone contributes $1+W(F)>D(F)$
failed posts if its attempts are exhausted. Nonnegativity rules this
out unless the interval contains a saturated enrollment.
\end{proof}

\begin{example}[A failed attempt with no empty witness]\label{ex:retry}
Put two occurrences, delay both certificates and let two removers
enroll without posting. Put and certify a third occurrence. A new
remover enrolls at index $2$ and delays its bid $[0,3)$. Another
remover enrolls and posts at index $3$. After one more put and
certificate the posts arrive in order $0,1,2$.

\begin{center}
\small
\begin{tabular}{@{}lcccccl@{}}
\toprule
Last record & $L$ & $G$ & $W$ & $S$ & $D$ & Grant\\
\midrule
Certify three occurrences & 3 & 0 & 2 & $\varnothing$ & 2 & \\
Enroll at $2$  & 3 & 1 & 3 & $\varnothing$ & 2 & \\
Enroll at $3$  & 3 & 2 & 4 & $\varnothing$ & 2 & \\
Post $[1,3)$ at $3$ & 3 & 2 & 3 & $\{1\}$ & 2 & $1$\\
Certify four occurrences & 4 & 2 & 3 & $\{1\}$ & 2 & \\
Post $[0,2)$ at $0$ & 4 & 3 & 2 & $\{0,1\}$ & 1 & $0$\\
Post $[0,2)$ at $1$ & 4 & 3 & 1 & $\{0,1,2\}$ & 1 & $2$\\
Post $[0,3)$ at $2$ & 4 & 3 & 0 & $\{0,1,2\}$ & 0 & none\\
\bottomrule
\end{tabular}
\end{center}
The score stays strictly below the limit throughout attempt $2$.
Its failure costs one unit of $D$. This caller can make two more
attempts because there were two missing bids when it enrolled.
\end{example}

\section{Choosing occurrences without knowing the order}\label{sec:selection}

Write $x_0,\ldots,x_{m-1}$ for the occurrences in the order of
$\putop$ records, and $P_j=\{x_0,\ldots,x_{j-1}\}$.
These are proof variables. In general a process knows neither this
list nor all of its prefixes.

\subsection{Batches}

Initially $L=0$ and finally $L=m$, since even the last put is
certified by its enqueue. At a step where $L$ rises from $\ell$
to $u$, \emph{activate} the batch $P_u\setminus P_\ell$.
Associate with it the positions $\ell,\ldots,u-1$. These batches
partition all occurrences. For the holder of a grant $r$, call
$x_r$ its \emph{representative}. It exists by
Proposition~\ref{prop:grant} and Lemma~\ref{lem:accuracy}.
Distinct grants have distinct representatives. A holder does not
have to identify its representative.

\begin{lemma}[Visible boundaries]\label{lem:batch}
Let $\ell\le r<u$ be the position interval of the holder's batch.
The family $\V$ used by that holder contains both $P_\ell$ and $P_u$.
Consequently the computable set
\begin{equation}\label{eq:pool}
 C(\V,r)=
 \left\{x\in\bigcup\V:
    \forall V\in\V,\quad (x\in V)\ \Longleftrightarrow\ (r<|V|)\right\}
\end{equation}
contains $x_r$ and is contained in $P_u\setminus P_\ell$.
\end{lemma}

\begin{proof}
By the grant, the score has passed $r$ by the cut immediately
after the post. So has $L$. At every cut with positive limit the
prefix of that size is among the public certificates, since every
index is at most the enrollment count. These certificates persist,
and $\varnothing$ is explicitly included. Thus the limits on both
sides of the activation have their prefixes in $\V$, even if the
post itself caused the activation. All public sets are prefixes,
so $x_r$ satisfies every test in \eqref{eq:pool}. The two boundary
tests exclude everything in $P_\ell$ and outside $P_u$.
\end{proof}

A late certificate can cut an old batch into smaller sets of candidates
for a new holder. Holders may therefore have different initial pools
even for the same batch. They may also compete for the same occurrence.
The following procedure handles both situations.

\subsection{Publishing before testing}

The holder in process $p$ starts with pool $C=C(\V,r)$ and an empty
set $T$ of failed targets. A trial works as follows.
\begin{enumerate}
\item Choose the least $x\in C\setminus T$ in the fixed encoding.
Append $\offer(x,p,C)$, publishing the current pool, then append
$\test(x)$.
\item If the reply to this test contains no earlier $\test(x)$,
return $\mathrm{value}(x)$.
\item Otherwise, for each process $j$ append a $\peek$ record.
For the read corresponding to $j$, add to $C$ all sets $A$ in
$\offer(x,j,A)$ messages in that reply. After scanning the processes,
add $x$ to $T$ and start another trial.
\end{enumerate}
These tests and reads are themselves ordinary appends. A failed
tester need not determine the identity of the winner. In the formal
program one extra $\peek$ ends each failed trial. Its reply is
ignored. For totality the program has a budget of
$(|\bigcup\V|+1)(n+3)$ appends for selection.
It can use a default target for an empty difference and a default
response at exhaustion. We show that neither case is reachable.

\begin{lemma}[Selection]\label{lem:selection}
A holder in a batch of size $b$ wins in at most $b$ trials.
The occurrences returned to different holders are distinct and
each belongs to its holder's batch.
\end{lemma}

\begin{proof}
Consider all holders together in append order, with their representatives
fixed by the full execution. Every pool contains its owner's representative
and is contained in that owner's batch. Indeed this holds initially by
Lemma~\ref{lem:batch}. An offer on $x$ is made from a pool containing
$x$. Any two such pools therefore belong to the same batch, since
batches partition the occurrences. All unions after a failed test
preserve both inclusions. This argument also applies to an offer whose
tester has not yet run.

Store in the proof, for every tested $x$, the representative of its
first tester. That tester exits on winning. The stored representatives
are all distinct because no holder wins twice and grants are distinct.
If a holder loses a test on $x$, the winning offer preceded the
winning test, which in turn preceded the losing test. The read for
the winning process therefore finds that offer, even if the winner
takes no further steps. By the end of the scan $C$ contains the
winner's representative.

At the start of each trial the pool thus contains at least $|T|+1$
distinct occurrences, one representative for each failed target and
the current holder's own. Each failed target was previously in the pool,
which only grows. Hence $C\setminus T$ is nonempty and a loss adds a
fresh member of the fixed batch to $T$. To make the induction explicit,
at each offer use this count to justify the choice of target, at a test
record a winner only on the first test, and at a scan use only earlier
offers. These implications preserve the assertions for interleaved
trials as well. If the batch has size $b$, a holder cannot finish
$b$ losses. Each trial uses at most $n+3$ appends and
$b\le|\bigcup\V|$ by visibility of $P_u$. Thus the defaults are
unreachable. There is only one first test of each occurrence,
which proves distinctness.
\end{proof}

\begin{example}[A forced change of target]\label{ex:help}
Two processes put $x$ and then $y$, with $\mathrm{value}(x)\neq\mathrm{value}(y)$
and with the encoding of $y$ smaller than that of $x$. The writer of $x$ pauses after its put. The writer
of $y$ certifies $\{x,y\}$, finishes, then starts a dequeue, receives
number $0$, offers its pool on $y$ and pauses before testing.
Both items belong to one batch, and the holder's initial pool contains
both. Now the writer of $x$
certifies $\{x\}$, finishes and receives number $1$ in a dequeue.
The new certificate leaves only $y$ in this holder's initial pool.
It too offers on $y$ and pauses before testing.

If the holder of $0$ wins the test on $y$, the holder of $1$ loses.
Its scan then acquires $\{x,y\}$ and it returns $x$. If the holder
of $1$ wins, the holder of $0$ must return $x$. Thus a caller can
force which value a paused caller will return. With the holder of
$0$ paused immediately before its test, its two possible values
shrink to one as the other runs alone through its win. No later
holder can compete for either occurrence, by Lemma~\ref{lem:selection}
and its pool invariant. The appends in this example can run one at a
time, including all physical steps of each append.
\end{example}

\section{The sequential history}\label{sec:history}

Use one serialization of the appends for the entire completed execution.
For an index $k$, say a counter \emph{crosses} $k$ at a record where
its value before is at most $k$ and its value after is strictly greater
than $k$. Each crossing is unique, but a single record may cross
several indices.

\begin{lemma}[Placement]\label{lem:placement}
Each occurrence $x_k$ is activated between its own put and its own
certificate, inclusive. For each grant $r$, the score crosses $r$
between the enrollment of the successful attempt and its post,
inclusive. The activation of $x_r$ is no later than that crossing.
\end{lemma}

\begin{proof}
Before the put there are at most $k$ occurrences, so $L\le k$.
The enqueue's own certificate has size $k+1$. The second assertion
is Proposition~\ref{prop:grant}. The last follows from $G\le L$.
\end{proof}

All members of a batch are thus live at its activation. We can
permute them over that batch's positions. For each granted $r$,
assign position $r$ to the occurrence actually selected by its
holder. By Lemma~\ref{lem:selection} these assignments are injective
within each batch. Fill the unassigned positions of each batch
bijectively with its remaining occurrences. This gives a list
$z_0,\ldots,z_{m-1}$ of all occurrences with the same activation
steps as the original list, position by position.

\begin{proposition}[FIFO order]\label{prop:linear}
The completed calls have a legal sequential order respecting every
separation in which all appends of one call precede all appends
of another.
\end{proposition}

\begin{proof}
For each dequeue exhausting its attempts, choose one saturated
enrollment supplied by Proposition~\ref{prop:empty}. Process the
records in serialization order, emitting the following block for
each record, with counters $(L,G)$ just before and $(L',G')$ just after.
\begin{enumerate}
\item Emit all empty dequeues assigned to the starting cut of this
record, in any order.
\item Emit the enqueues of $z_L,\ldots,z_{L'-1}$ in that order.
\item Emit the dequeues with numbers $G,\ldots,G'-1$ in that order.
\end{enumerate}
Ranges with equal endpoints are empty. Just before this block the
queue contains exactly $z_G,\ldots,z_{L-1}$, initially the empty
list. The first step can be nonempty only if $G=L$. The second step
extends the list to end at position $L'-1$. Since $G'\le L'$, the
third can remove exactly the requested prefix, and the definitions
of $z_r$ and the selection procedure give the actual return values.
The remaining list proves the invariant for the next block.

Every enqueue appears exactly once, by activation. The grant
bijection of Proposition~\ref{prop:grant} gives every nonempty
dequeue exactly once. The empty witnesses place all remaining calls
exactly once. Each call is assigned to a record between its first
and last append, by Lemma~\ref{lem:placement} and
Proposition~\ref{prop:empty}. This proves the order assertion,
including in the presence of ties.
\end{proof}

The proof uses the freedom to choose the order of a batch after
seeing the results. In Example~\ref{ex:help}, take the prefix
ending at the return of the enqueue of $y$, with the writer of $x$
still paused and no dequeues invoked. If the writer of $y$ now
runs a dequeue alone, it takes $y$. Alternatively, let the writer
of $x$ finish before the first dequeue is invoked. The certificate
$\{x\}$ then forces the first dequeue to take $x$.
The completed enqueue of $y$ must already be in any linearization
of the common prefix. Its order relative to $x$ cannot accommodate
both continuations in a prefix-preserving assignment.

\section{Implementing the unordered log}\label{sec:hardware}

This section gives the implementation needed in
Section~\ref{sec:records}. The log is a form of atomic
write-and-snapshot. The construction draws on snapshot
helping~\cite{collect}, write-and-snapshot techniques~\cite{AW},
and the descending levels of Afek, Gafni and Morrison~\cite[Algorithms
3 and~5]{AGM}. David's blurred history with append-registers
\cite[Chapter~3]{David} also illustrates the distinction between
seeing earlier contributions and knowing their order. We give the
algorithm and proof here so that no additional object or
implementability result is needed.

\begin{proposition}\label{prop:log}
Using only registers and test-and-set, a process can append a named
record in finitely many of its own steps. In every finite execution
of completed appends with fresh names and sequential callers, there
is a serialization respecting non-overlap in which each reply is
precisely the set of preceding records.
\end{proposition}

There are two orders to keep separate. Raw snapshots see the order
of announcements to single-writer registers. Appends can be serialized
in a different order because simultaneous scans can see the same set,
including each other's announcements.

\subsection{Data and code}

Use registers $\News[p]$ for processes $p$, $\Level[k]$ for positive
integers $k$, and $\Mark[k,l,p]$ for $k\ge0$, $0\le l<n$.
Use a test-and-set bit $\Bit[k,l]$ at each such pair $k,l$.
A news register stores a pair $(N,H)$ of sets of records, initially
$(\varnothing,\varnothing)$. A level register holds a set, initially
empty. Treat level zero as permanently installed with the empty set.
A mark register is initially empty and can store one report $(e,V)$
consisting of a named record and a set of records. A collect of a
family of $n$ registers consists of $n$ separate reads in a fixed order.

\paragraph{Announce and scan.}
To append record $e$, process $p$ performs the following steps.
\begin{enumerate}
\item Read $(N,H)$ from $\News[p]$, set $N'=N\cup\{e\}$ and write
$(N',H)$ to $\News[p]$.
\item Perform $n+2$ collects of all news registers.
If some consecutive pair of collects agrees in the first component
at every process, take the earliest such pair and set $R$ to the
union of those first components. Otherwise choose the least $j$
whose first component grew in size by at least two from the first
collect to the last. Take $R$ from the \emph{second} component
read at $j$ in the last collect.
\item Save $(N',R)$ to $\News[p]$ and write $R$ to $\Level[|R|]$.
\end{enumerate}

\paragraph{Descend.}
For $k=|R|-1,|R|-2,\ldots,0$, read $V=\Level[k]$ and enter the
contest below with report $(e,V)$. Include the caller's own report
in the result even if absent. Let $A$ be the set of first components
of these reports and $U$ the union of their second components.
If
\[
 (k=0\text{ or } U\ne\varnothing)\qquad\text{and}\qquad e\notin U,
\]
stop and return $(U\cup A)\setminus\{e\}$. Otherwise descend further.

\paragraph{Contest at level $k$.}
For stages $l=n-1,n-2,\ldots,0$ perform the following.
\begin{enumerate}
\item Write the report to $\Mark[k,l,p]$. Collect all $\Mark[k,l,j]$
at this level and stage. Form the set of distinct reports seen.
\item If its size is $l+1$, apply $\tas$ to $\Bit[k,l]$. If the old
bit was zero, win the contest at this stage and return that set to
the descending loop. In all other cases continue to the next stage.
\end{enumerate}

In the program a missing helper or loop exhaustion gives an empty
set as a fallback. All loops are finite regardless of the data read.
In particular, once $R$ is obtained the number of levels is fixed.
We prove that no fallback is reached in a completed execution.

\subsection{Raw cuts and participation}

\begin{lemma}[Raw snapshot]\label{lem:raw}
For each append, $R$ is exactly the set of records announced at
some cut strictly after its announcement and before its save.
\end{lemma}

\begin{proof}
Only process $p$ writes $\News[p]$. Its first component grows by
one at each announcement and stays unchanged at a save. Its second
component changes only at saves. With two agreeing consecutive
collects, every first component has the observed value at the cut
between those collects, by monotonicity.

Otherwise each of $n+1$ adjacent pairs shows a strict increase for
some process. At least one process shows two such increases and is
eligible as a helper. Between the two reads of the chosen process
in the first and last collects there were at least two fresh
announcements by that process. Between them it saved the result
of a scan begun after the first read. The second component at
the last read holds that result or the result of a still later
completed scan. In either case the whole interval from the
helper's announcement to its save lies within the present scan.
Induction on physical save time proves the claim, even when the
helper itself used a helper.
\end{proof}

All raw sets therefore contain their own records and form a chain
under inclusion. They are ordered by size, with equal sizes giving
equal sets. Once a positive level $k$ is installed, every subsequent
write to it has the same value $R_k$. Write $R_0=\varnothing$.
A report at level $k$ contains either an empty observation or $R_k$.
This holds also when the first installation comes during the contest.

\begin{lemma}[Single participation]\label{lem:floor}
If every physical step of append $a$ precedes every step of append
$b$, then $b$ visits no level below the size of the raw set of $a$.
In particular at most one append of each process visits a given level.
\end{lemma}

\begin{proof}
Put $k=|R(a)|$. The raw set of $b$ strictly contains $R(a)$, which
does not include $b$'s record. At level $k$ the latter append would
itself read $R_k=R(a)$. Every report read in that contest comes from
an actual write at that level. Its second component is a subset of
$R_k$, even if marks could be overwritten. Since the visitor includes
its own observation, the union is $R_k$. The stopping rule therefore
prevents descent below $k$. Append $a$ visits only levels strictly
below $k$. Sequential calls of each process thus use disjoint levels.
\end{proof}

The proof of Lemma~\ref{lem:floor} uses neither the cardinality bound
on contest participation nor the existence of a contest winner.
This is the reason for explicitly including one's own report.

\subsection{A contest gives a prefix}

\begin{lemma}\label{lem:contest}
At a fixed level each visitor wins exactly one stage. Call its winning
stage its ticket. Tickets of distinct visitors differ, and the set
returned by each visitor consists exactly of the reports of visitors
with tickets at most its own.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:floor} the $n$ mark registers of a stage are each
written at most once. The reports distinguish their writers by fresh
record names. By downward induction at most $l+1$ visitors reach
stage $l$. The bound holds at the first stage. If exactly $l+1$
visitors reach a stage, the last writer sees all $l+1$ reports
in its subsequent collect. There is therefore at least one test,
and exactly the first test succeeds. At most $l$ visitors proceed.
If fewer than $l+1$ reach the stage, at most $l$ can proceed anyway.
In particular the sole visitor reaching stage zero, if any, wins.

A winner saw $l+1$ distinct reports, so it saw every visitor to
its stage. These are precisely the visitors with winning stage at
most $l$, since stages are traversed in descending order. There is
at most one winner per stage.
\end{proof}

\subsection{Linking different levels}

Every append stops, at latest at level zero. Suppose append $a$
stops at level $k$. Its union of observations is exactly $R_k$,
since the stopping condition requires a nonempty observation at
positive levels. Its own record $e_a$ is outside $R_k$. If $I_a$
is the returned set with $e_a$ added back, then
\begin{equation}\label{eq:inclusive}
 I_a=R_k\ \cup\
 \{e_b:b\text{ visits }k\text{ with ticket at most that of }a\}.
\end{equation}

\begin{proof}[Proof of Proposition~\ref{prop:log}]
Order all appends by increasing stopping level, breaking ties by
increasing ticket at that level. For any two appends $a$ before $b$
in this order we show $e_a\in I_b$ and $e_b\notin I_a$.
At a common stopping level both assertions follow from
\eqref{eq:inclusive}, the exclusion of $e_b$ from the installed
set, and Lemma~\ref{lem:contest}.

Suppose $a$ stops at $k$ and $b$ at $l>k$. The sets at both
levels are installed and $R_k\subseteq R_l$. Thus $e_b\notin R_k$.
Also $b$ never visited level $k$, so $e_b\notin I_a$.
If $e_a\in R_l$ there is nothing more to prove. Otherwise $|R(a)|>l$,
since a smaller or equal raw set would be contained in $R_l$ and
contains $e_a$. So $a$ passed through $l$. At that level its union
of observations must have been empty, since otherwise it would have
stopped there. The visitor $b$ saw a nonempty union. By
Lemma~\ref{lem:contest}, the unions are nested in ticket order, so
$a$ had the earlier ticket at $l$. Equation~\eqref{eq:inclusive}
then gives $e_a\in I_b$.

Every record in an inclusive result has an actual source among
the appends, either by Lemma~\ref{lem:raw} or by the contest.
Removing the caller's own record now gives exactly the predecessors.
Finally, if all steps of $a$ precede all steps of $b$, the stopping
level of $a$ is strictly less than $|R(a)|$ and that of $b$ is at
least $|R(a)|$ by Lemma~\ref{lem:floor}. This proves preservation of
non-overlap. Termination follows from the finite loops.
\end{proof}

\section{Physical executions and progress}\label{sec:progress}

\begin{proof}[Proof of Theorem~\ref{th:main}]
Inline the append implementation at each call site.
All records, reports and register values are finite. Use distinct
tags for news, level and mark registers, and code their indices by
iterating a pairing function on natural numbers. Code $(k,l)$ in the
independent bit bank by the same pairing function. Finite products,
tagged alternatives and lists have self-delimiting binary codes.
A finite set is encoded as a list in a fixed order of the element
codes. A nonempty tag on stored values reserves the empty string for
the initial value. Decoding the initial string gives the empty
structured cell. Injective addresses and decoding after encoding
give a one-for-one implementation of all the shared steps.

A call uses two appends to enqueue or a finite number of appends
to dequeue. In the latter case the first response fixes the bound
on attempts and the successful post, if any, fixes the bound on
selection. Each append itself finishes after finitely many steps by
the bounds on collects, levels and stages. The finite bounds work
even if fallback branches are included. Thus termination is independent
of the safety proof, and a process receiving infinitely many steps
cannot remain in the same call forever.

Take any finite prefix. In a separate continuation, allow no new
invocations and give the processes steps cyclically. Each pending
operation terminates, so after a finite number of steps all calls
are complete. This continuation is only a witness for the proof.
No assumption is made about which processes run in the actual future.

In this completed execution decompose each call into the physical
transcripts of its appends. Each has a fresh name and takes at least
one physical step. Proposition~\ref{prop:log} supplies a common
serialization for all these appends. A caller's successive appends are
non-overlapping. Induction along its transcript therefore reproduces
exactly its arguments and replies in the client of
Section~\ref{sec:records}, including all choices depending on previous
replies. Calls separated by a return and a later invocation have all
their respective appends in that order. Proposition~\ref{prop:linear}
now gives a legal sequential queue history respecting real time.
It includes exactly the invocations of the original prefix, retaining
all its responses and supplying responses to its pending calls.
This proves linearizability and completes the construction.
\end{proof}

\section{Machine verification}\label{sec:lean}

Theorem~\ref{th:main} is machine-checked in Lean~4 (\code{v4.35.0}) in two
pinned public repositories:
\begin{itemize}
\item The standalone Comparator-packaged repository
  \href{https://github.com/truth-mines/common-two-queue/commit/e46e3efc6a638816f86436931ac4fc3b23443c47}{\nolinkurl{truth-mines/common-two-queue}}
  at commit \nolinkurl{e46e3efc6a638816f86436931ac4fc3b23443c47}, where
  \code{Challenge.lean} defines the shared-memory model and specification over
  Mathlib alone and \code{CommonTwoQueue.lean} proves
  \nolinkurl{CommonTwoQueue.waitFreeExactFIFO} together with three
  definition-fidelity checks (\nolinkurl{ram_hardware_read_write},
  \nolinkurl{ram_hardware_test_and_set}, and \nolinkurl{fifo_sequential_example}).
\item The upstream development repository
  \href{https://github.com/tomato414941/truth-mines/commit/ecdf5b842fadd8c0838d3d60b77165b2375c49c7}{\nolinkurl{tomato414941/truth-mines}}
  at commit \nolinkurl{ecdf5b842fadd8c0838d3d60b77165b2375c49c7}, where
  \href{https://github.com/tomato414941/truth-mines/blob/ecdf5b842fadd8c0838d3d60b77165b2375c49c7/TruthMines/CommonTwoQueue/Main.lean}{\nolinkurl{TruthMines/CommonTwoQueue/Main.lean}}
  proves \nolinkurl{TruthMines.CommonTwoQueue.waitFreeExactFIFO}, which takes
  $n\ge2$ and supplies the driver \code{Queue.binary}, proofs of
  primitive-recursive effectiveness and correctness, and a single-word
  controller (\code{Nonempty (Controller d)}).
\end{itemize}
The driver \code{Queue.binary} is executable. A scheduler supplies
invocations, process ticks and pauses. A tick of a busy process
performs one primitive action or returns the result. The driver
can see the process identifier, the local call number, the request
and the replies so far in that invocation. In particular it has
no input carrying a serialization or the state of another process.

\paragraph{Finite control.}
The next instruction can be recovered by replay from the local
transcript. This can take considerable time. The proof checks that
the function is primitive recursive on standard encodings, including
on arbitrary finite reply sequences. Inlining uses the number of
remaining physical replies as a bound on the number of completed
subcalls during replay. The controller stores the local context in
a continuation word. A tag distinguishes a bit reply from a register
reply, and a write needs no incoming data. A return resets the private
word to encode the next call number. The controller is realized by a
finite table of instructions on local counters with bit input and
output. Each referenced counter can in turn be represented by the head
position on a two-way tape with a permanent mark at the origin.

\paragraph{Proof guide.}
The following are entry points for the main arguments. Each row gives
module names relative to the development directory.
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Argument & Modules \\
\midrule
Client and its observations & \code{Records}, \code{Client}, \code{QueueOrigin}\\
Insertion and bounds & \code{Parking}, \code{Score}, \code{Ledger}\\
Grant and empty witnesses & \code{Witness}, \code{Awards}, \code{Absence}\\
Certified batches & \code{Views}, \code{Crossings}, \code{Batches}\\
Failed probes and winners & \code{Allocation}, \code{Probe}, \code{Matching}\\
Sequential order & \code{Permutation}, \code{Blocks}, \code{Completed}\\
Raw snapshots and levels & \code{Log}, \code{Snapshot}, \code{Levels}, \code{Single}\\
Contests and serialization & \code{Roster}, \code{Nested}, \code{Serialize}, \code{LinearLog}\\
Individual progress and completion & \code{Freedom}, \code{Extension}, \code{Criterion}\\
Binary memory and controller & \code{Wire}, \code{Controller}, \code{Main}\\
Effective computation & \code{Effective/Driver}, \code{Counter/Control}\\
\bottomrule
\end{tabular}
\end{center}

The proof assigns hidden representatives and chooses an order only
when reasoning about executions. It proves that changing hidden
ownership tags without changing the visible data cannot affect the
next probe. Similarly, the proof of the log derives the full set of
visitors from the physical steps. Only the protocol's own reads,
writes and test-and-set replies are used at run time.

\paragraph{Axioms and trust boundary.}
In the standalone repository at commit
\nolinkurl{e46e3efc6a638816f86436931ac4fc3b23443c47}, \code{Challenge.lean}
states the four target theorems with \code{by sorry} placeholders as the
\nolinkurl{leanprover/comparator} specification, while
\code{CommonTwoQueue.lean} proves all four targets without \code{sorry}
(re-exported by \code{Solution.lean}) using no axioms outside the standard
Lean~4 axioms \code{propext}, \code{Classical.choice}, and \code{Quot.sound}.
In continuous integration, the standalone repository passes
\nolinkurl{leanprover/comparator} (confirming that every proven target uses
only those permitted axioms) as well as independent kernel verification by
\code{con-ron} (9{,}686 declarations accepted with \code{--verified}) and
\code{nanoda} under Lean~4 \code{v4.35.0}. The same standalone Lean
formalization was previously reported in
\href{https://isitsolved.com/journal/2612.01474/wait-free-linearizable-exact-fifo-queues-in-common2-for}{\nolinkurl{iis:2612.01474}}.
No external numerical verifier
scripts are used. The trust boundary consists of the Lean~4 and independent
kernels, the three standard axioms above, and the operational definitions in
\code{Challenge.lean} (ordinary per-prefix Herlihy--Wing linearizability with
complete-all-invoked witnesses, unbounded $\N$-indexed register and
test-and-set address spaces, arbitrary finite binary strings \code{List Bool},
fixed finite $n\ge2$, and no uniform per-operation step-complexity bound across
histories).

\paragraph{Independent specification.}
The \href{https://github.com/tomato414941/truth-mines/blob/ecdf5b842fadd8c0838d3d60b77165b2375c49c7/papers/common-two-queue/external-check.md}{supplement}
at pinned upstream commit \nolinkurl{ecdf5b842fadd8c0838d3d60b77165b2375c49c7}
derives \nolinkurl{AtlasA.Shared.TCS3416} directly from
\nolinkurl{TruthMines.CommonTwoQueue.waitFreeExactFIFO} using the TCS500
definitions~\cite{TCS}, and reports that
\nolinkurl{TruthMines.CommonTwoQueue.waitFreeExactFIFO} and
\nolinkurl{CommonTwoCheck.solves} depend only on \code{propext},
\code{Classical.choice}, and \code{Quot.sound}.
It implements the counter table on the specified multitape machine
and relates scheduler configurations after every event. The relation
tracks both banks, private words, pending invocation times and the
history of calls, including the times and values of all responses.
The proof of the queue itself has no dependency on TCS500.

\bibliographystyle{plain}
\bibliography{references}

\end{document}